\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,vmargin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{refblue}{RGB}{0,32,193}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,
  pdfauthor={Ruilin Shi},pdftitle={Eventual Evasiveness of Subgraph Containment},
  pdfsubject={Deterministic edge queries and finite families of forbidden subgraphs}]{hyperref}
\usepackage{enumitem}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{akr}{Aanderaa--Karp--Rosenberg Conjecture}
\newtheorem*{question}{Question}
\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\XX}{\mathcal X}
\newcommand{\LL}{\mathcal L}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\calB}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\invsum}{\mathcal S}
\title{Eventual Evasiveness of Subgraph Containment}
\author{Ruilin Shi\thanks{Department of Mathematics, Duke University, Durham, NC 27710, USA.
\href{mailto:ruilin.shi@duke.edu}{\texttt{ruilin.shi@duke.edu}}}}
\date{\vspace{-1em}}

\begin{document}
\maketitle
\begin{abstract}
Let $H$ be a fixed finite simple graph with at least one edge. We prove that for every sufficiently large $n$, any deterministic algorithm that uses adjacency queries to decide whether an $n$-vertex graph contains a copy of $H$ must query all $\binom{n}{2}$ pairs in the worst case. The copy need not be induced. The same conclusion holds for deciding whether the graph avoids every member of a fixed nonempty finite family of graphs, each with an edge. Babai, Banerjee, Kulkarni and Naik proved the single-graph result under the Weak Chowla conjecture. We bypass this conjecture using a recent theorem on the largest prime factor of $q-1$ for primes $q$. We construct group actions for many distinct primes that give the same alternating sum over quotient graphs. A parity argument makes this sum nonzero, whereas nonevasiveness would force it to be divisible by a product of primes larger than its absolute value.
\end{abstract}

\begin{center}
\small\textit{Mathematics Subject Classification (2020).} Primary 68Q17. Secondary 68R10, 05C25.
\end{center}

\section{Introduction}\label{sec:intro}

Suppose that we are given the vertex set of a graph $G$ and wish to decide whether $G$ has a given property. At each step we may choose two distinct vertices and ask whether they are adjacent. The choice may depend on all previous answers. How much of the graph must we see before we can decide?

All graphs in this paper are finite, simple and undirected. Write $[n]=\{1,\ldots,n\}$. A \emph{graph property} on $[n]$ is a collection of graphs on $[n]$ invariant under relabelling. It is \emph{nontrivial} if some graphs have the property and some do not. It is \emph{increasing} if adding edges preserves it, \emph{decreasing} if deleting edges preserves it, and \emph{monotone} if it is increasing or decreasing. Let $D(\PP)$ be the minimum, over all correct deterministic algorithms for $\PP$, of the maximum number of queries made on any input. Repeated queries can always be omitted. A property is \emph{evasive} if $D(\PP)=\binom n2$. Complementing the output preserves the number of queries.

Rosenberg~\cite{Rosenberg} asked whether every nontrivial graph property requires a quadratic number of queries. The general assertion has counterexamples~\cite{Best}. The Aanderaa--Rosenberg conjecture asks for this bound for nontrivial monotone properties. Best, van Emde Boas and Lenstra~\cite{Best} formulated the stronger conjecture usually attributed to Karp.

\begin{akr}
For every $n\ge 2$, every nontrivial monotone graph property on $[n]$ is evasive.
\end{akr}

Rivest and Vuillemin~\cite{RV} settled the quadratic lower bound by proving that $D(\PP)\ge n^2/16$ for every such property. Kleitman and Kwiatkowski~\cite{KK} improved this to $n^2/9$. A fundamental advance came in 1984 when Kahn, Saks and Sturtevant~\cite{KSS} associated a simplicial complex with a monotone property and showed that nonevasiveness forces this complex to be contractible. Using a fixed-point theorem of Oliver~\cite{Oliver}, they proved the conjecture whenever $n$ is a prime power. For general $n$ they obtained a lower bound of $n^2/4-o(n^2)$. Korneffel and Triesch~\cite{KT} and Scheidweiler and Triesch~\cite{ST} subsequently raised the leading constant to $8/25$ and $1/3$, respectively. We refer the reader to Miller~\cite{Miller} for a survey of the topological method.

\paragraph{Subgraph containment.}
Every increasing property on $[n]$ can be specified by the graphs that are minimal under edge deletion among those having the property. Indeed, we may delete edges from any positive input until we reach such a graph. Conversely, containing one of these graphs suffices by relabelling and monotonicity. We can also delete isolated vertices from these minimal graphs, since a copy of the remaining graph extends to a copy of the original by using unused vertices. In general the resulting list depends on $n$. What happens when a single finite list works for all sufficiently large $n$?

Already the case of one graph has a long history. Write $D_H(n)$ for the complexity of deciding whether an $n$-vertex graph contains a subgraph isomorphic to $H$. Throughout, a copy need only preserve edges, so extra edges among its vertices are allowed. In 1976, Bollob\'as~\cite{Bollobas} proved that $D_{K_t}(n)=\binom n2$ for every $2\le t\le n$.

For an arbitrary fixed graph $H$ with an edge, Chakrabarti, Khot and Shi~\cite[Theorem~5.1 and Corollary~5.2]{CKS} proved exact evasiveness for all $n$ in an infinite arithmetic progression and deduced
\[
                    D_H(n)\ge \binom n2-O_H(n).
\]
Thus at most a constant times $n$ queries can be saved in the worst case, with the constant depending on $H$. For bipartite $H$ they proved exact evasiveness for every sufficiently large $n$~\cite[Theorem~5.3]{CKS}. They also treated monotone Boolean combinations of containment tests under an arithmetic restriction on $n$~\cite[Theorem~5.5]{CKS}.

Babai, Banerjee, Kulkarni and Naik~\cite[Theorem~1.3]{BBKN} reduced the possible deficit to a constant, proving
\[
                    D_H(n)\ge \binom n2-O_H(1).
\]
They also stated that equality with $\binom n2$ holds for a set of orders of asymptotic density one, deferring the proof of this part in their conference paper. In other words, the proportion of exceptional orders up to $x$ tends to zero as $x$ tends to infinity. For \emph{every} sufficiently large $n$, they obtained exact evasiveness under their Weak Chowla conjecture~\cite[Conjecture~1.2]{BBKN} on primes in arithmetic progressions. For each $\eps>0$ there are infinitely many primes $q$ for which some integer $s\ge 0$ satisfies
\[
                   2^s\mid q-1
             \qquad\text{and}\qquad
                   (q-1)/2^s\le q^\eps .
\]
These results leave a precise question. For a fixed $H$, can one save even a single query in the worst case for infinitely many orders?

\subsection{Our results}

We answer this question in the negative for every fixed graph with an edge. Our proof uses a theorem on the prime factors of $q-1$ for primes $q$, recently obtained by OpenAI~\cite{PD}. We state the precise number-theoretic input in Section~\ref{sec:arithmetic} and give all the arguments needed to pass from it to evasiveness.

\begin{theorem}\label{th:single}
For every fixed graph $H$ with at least one edge there is an integer $n_0(H)$ such that $D_H(n)=\binom n2$ for every $n\ge n_0(H)$. That is, every deterministic algorithm that decides whether a graph on $[n]$ contains $H$ as a subgraph by adaptively asking whether pairs of vertices are adjacent must query all $\binom n2$ pairs on some input.
\end{theorem}

More generally, a graph is \emph{$\FF$-free} if it contains no member of $\FF$ as a subgraph. We say that a property defined for each $n$ is \emph{eventually evasive} if it is evasive for every sufficiently large $n$.

\begin{theorem}\label{th:family}
Let $\FF$ be a fixed nonempty finite family of graphs, each with at least one edge. Then the property of being $\FF$-free is eventually evasive.
\end{theorem}

Theorem~\ref{th:single} follows from Theorem~\ref{th:family} by taking $\FF=\{H\}$ and complementing the answer. The edge hypothesis is necessary, since every sufficiently large graph contains any prescribed edgeless graph.

A Boolean function $f:\{0,1\}^t\to\{0,1\}$ is \emph{increasing} if changing an input bit from $0$ to $1$ cannot decrease its value. It is \emph{decreasing} if the same change cannot increase its value. Write $I_H(G)=1$ if $G$ contains $H$ and $I_H(G)=0$ otherwise.

\begin{corollary}\label{cor:bool}
Let $H_1,\ldots,H_t$ be fixed graphs, each with an edge, and let $f:\{0,1\}^t\to\{0,1\}$ be a fixed nonconstant increasing Boolean function. Deciding whether
\[
                     f(I_{H_1}(G),\ldots,I_{H_t}(G))=1
\]
is eventually evasive. The same holds for a nonconstant decreasing function.
\end{corollary}

\begin{proof}
For $S\subseteq[t]$, let $\mathbf1_S$ have ones on $S$ and zeros elsewhere. Take all inclusion-minimal $S$ with $f(\mathbf1_S)=1$. At least one exists and none is empty. For each such $S$, take all possible unions of one copy of $H_i$ for each $i\in S$, allowing arbitrary overlaps between the copies. Up to isomorphism there are only finitely many such unions since each has at most $\sum_i |V(H_i)|$ vertices. Every union has an edge.

If $f$ accepts, the set of tests that succeed contains some such $S$, and choosing their copies gives a union in $G$. Conversely a copy of a union makes every test indexed by its $S$ succeed, so $f$ accepts. Apply Theorem~\ref{th:family} to this family and complement the answer. For decreasing $f$ apply the increasing case to $1-f$.
\end{proof}

\subsection{Proof ideas and challenges}

The starting point, as in~\cite{CKS,BBKN}, is to divide the vertices into $r$ blocks. We seek a group of vertex permutations for which every invariant $\FF$-free graph has no edges within blocks, and between any two blocks has either all edges or none. Such a graph is specified by a graph $J$ on $[r]$. If every block is large enough, whether the resulting graph is $\FF$-free depends only on $J$. Let $A_r$ be the number of allowed $J$ with an even number of edges minus the number with an odd number of edges. The parity argument of Chakrabarti, Khot and Shi gives a progression of $r$ for which $A_r$ is odd.

The difficulty lies in making the block sizes add up to $n$ while retaining the required group structure. For subgraph containment, Babai, Banerjee, Kulkarni and Naik~\cite[Theorem~3.6]{BBKN} used prime blocks of order $q$ with a large power of two dividing $q-1$. This choice both forces a large clique in each internal edge orbit and gives a congruence modulo two. The latter contradicts the parity of $A_r$.

For sparse graph properties, the same authors used a multiplier of prime order~\cite[Section~5.1]{BBKN}. For containment we choose a large odd prime $\ell$ dividing $q-1$. The clique argument still works, but $\ell\mid A_r$ is consistent with $A_r$ being odd. Our main observation is that we can vary $\ell$ while keeping \emph{the same integer} $A_r$. We complete each choice of prime blocks by blocks of power-of-two order, splitting some of the latter so that the number of blocks is independent of $\ell$. The number $r$ can be kept logarithmic in $n$. Under nonevasiveness we would then have
\[
                  \prod_{\ell\in\LL}\ell
                       \ \le\ |A_r|\ \le\ 2^{\binom r2}
\]
for a set $\LL$ of distinct primes of cardinality at least a positive power of $n$. This is impossible for large $n$.

\paragraph{Organization of the paper.}
Sections~\ref{sec:congruence} and~\ref{sec:parity} prove the fixed-point congruence and parity lemma. Section~\ref{sec:arithmetic} supplies the arithmetic input and clique estimate. We construct the group actions in Section~\ref{sec:action}, prove Theorem~\ref{th:family} in Section~\ref{sec:main} and conclude in Section~\ref{sec:remarks}.

\section{A fixed-point congruence for decision trees}\label{sec:congruence}

We give a linear algebra proof of the fixed-point argument of Kahn, Saks and Sturtevant~\cite{KSS} and Oliver~\cite{Oliver} in the special case we need. See also~\cite[Theorem~2.1 and Lemma~2.2]{BBKN} and Miller~\cite[Chapter~4]{Miller} for the fixed-point and trace arguments.

Let $E$ be a finite set and $\Delta\subseteq 2^E$ a \emph{decreasing} family, meaning that every subset of a member is also a member. Its members are called \emph{faces}. A decision tree tests whether an unknown $S\subseteq E$ belongs to $\Delta$. Each internal node asks whether some $e\in E$ lies in $S$, the two branches give the possible answers and the leaves give the decision. The depth is the maximum number of queries on any path from the root to a leaf. We call $\Delta$ \emph{nonevasive} if some such tree has depth less than $|E|$.

Let a finite group $\Gamma$ act on $E$ by permutations preserving $\Delta$. This means that the identity acts trivially, a product acts by composition, and each permutation takes faces to faces. The \emph{orbit} of $e$ is $\{\gamma e:\gamma\in\Gamma\}$, and a set is \emph{invariant} if each group element takes it to itself. Thus invariant sets are exactly unions of orbits. For an invariant set $S$ let $o_\Gamma(S)$ count the orbits in $S$. Put
\[
     \invsum_\Gamma(\Delta)=
       \sum_{\substack{S\in\Delta\\ S\ \mathrm{invariant}}}
                      (-1)^{o_\Gamma(S)} .
\]
In particular, the empty set contributes $1$ when $\Delta$ is nonempty.

The \emph{order} of a finite group is its cardinality, and the order of an element $g$ is the least positive $j$ with $g^j=1$. A subgroup $B$ of $G$ is \emph{normal}, written $B\trianglelefteq G$, if $gBg^{-1}=B$ for every $g\in G$. In this case the cosets $gB=\{gb:b\in B\}$ form the quotient group $G/B$ under $(gB)(g'B)=(gg')B$. A group is \emph{cyclic} if all its elements are powers of one element. A direct product consists of tuples with multiplication in each coordinate.

\begin{proposition}\label{prop:oliver}
Suppose that $\Delta$ is nonempty, decreasing and nonevasive. Suppose also that
$P\trianglelefteq \Gamma_1\trianglelefteq\Gamma$, where each subgroup is normal in the next, and that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ is a direct product of groups of order two,
\item $\Gamma_1/P$ is cyclic, and
\item $|\Gamma/\Gamma_1|$ is a power of a prime $\ell$.
\end{enumerate}
Then $\invsum_\Gamma(\Delta)\equiv0\pmod\ell$. The trivial group is allowed in all three conditions.
\end{proposition}

\subsection{Chains and nonevasiveness}

Let $K(\Delta)$ consist of all chains $\varnothing\ne S_1\subsetneq\cdots\subsetneq S_i$ of faces, including the empty chain. The \emph{length} of a chain is its number $i$ of entries. Let $K$ be any collection of these chains containing the empty chain and closed under deletion of entries. For a field $k$, let $C_i(K;k)$ be the vector space with basis the chains of length $i$, and set $C_i=0$ for $i<0$. The boundary map $\partial:C_i\to C_{i-1}$ is given by
\[
 \partial(S_1,\ldots,S_i)=
     \sum_{j=1}^{i}(-1)^{j-1}(S_1,\ldots,S_{j-1},S_{j+1},\ldots,S_i).
\]
A chain of length one maps to the empty chain, whose own boundary is zero. The identity $\partial^2=0$ follows by pairing the two orders of deleting any two entries. We say that $K$ is \emph{exact over $k$} if
$\ker(\partial:C_i\to C_{i-1})=\im(\partial:C_{i+1}\to C_i)$ at every $i\ge0$.

\begin{lemma}\label{lem:tree}
If $\Delta$ is nonempty, decreasing and nonevasive, then $K(\Delta)$ is exact over the field $\F_2$ of two elements.
\end{lemma}

\begin{proof}
We first record two elementary facts over $\F_2$. If a fixed entry $U$ can be inserted into every chain lacking it, the chains are exact. Indeed, define $s$ to insert $U$ in its proper position when absent, and to give zero when $U$ is present. Then $\partial s+s\partial$ is the identity. The terms involving deletion of an entry other than $U$ cancel in pairs. Hence $\partial z=0$ implies $z=\partial(sz)$.

Second, if $K_1,K_2$ and $K_1\cap K_2$ are exact, so is $K_1\cup K_2$. Write a vector with zero boundary in the union as $x+y$, with $x$ supported on $K_1$ and $y$ on $K_2$. Then $\partial x=\partial y$ is supported on the intersection and has zero boundary. Write this vector as $\partial w$ in the intersection, taking $w=0$ if the vector is zero. Now $x+w$ and $y+w$ have zero boundary in their respective spaces. Both are boundaries, so their sum $x+y$ is a boundary.

Call a nonempty decreasing family $\calB$ a \emph{cone} with vertex $e$ if $S\cup\{e\}\in\calB$ for all $S\in\calB$. We claim that $K(\calB)$ is exact. When $\calB$ has only one maximal face, that face is nonempty and can be inserted at the top of every chain lacking it. Otherwise choose a maximal face $U$ and write $\calB$ as the union of $2^U$ and the family of subsets of the other maximal faces. Both families and their intersection are smaller cones with vertex $e$, since all maximal faces contain $e$. Their chain collections cover $K(\calB)$, as a nonempty chain belongs to the collection containing its top face. Their intersection consists of the chains of the intersection. The claim follows by induction on the number of faces and the second fact.

We now induct on $|E|$. For $|E|=0$ no tree has depth less than $|E|$. If the decision is constant, $\Delta=2^E$ by nonemptiness and $E\ne\varnothing$, so the cone argument applies. Otherwise let $e$ be the first query of a tree witnessing nonevasiveness. On $E\setminus\{e\}$ define
\[
  D=\{S\subseteq E\setminus\{e\}: S\in\Delta\},\qquad
  L=\{S\subseteq E\setminus\{e\}: S\cup\{e\}\in\Delta\}.
\]
With repeated queries omitted, the two subtrees have depth less than $|E|-1$ and decide $D$ and $L$, respectively. The family $D$ is nonempty and $L\subseteq D$. If $L$ is empty then $\Delta=D$ and induction suffices. Otherwise both $K(D)$ and $K(L)$ are exact by induction. The family
\[
                 \calB=L\cup\{S\cup\{e\}:S\in L\}
\]
is a cone, $\Delta=D\cup\calB$ and $D\cap\calB=L$. Applying the second fact to the chain collections proves the lemma.
\end{proof}

\subsection{Passing to invariant chains}

For a subgroup $B$ let $K^B$ be the chains fixed by every element of $B$. A permutation preserving a chain as a set of faces fixes each entry, since the entries have distinct sizes. In particular $K^B$ is closed under deletion of entries.

The next lemma is the involution case of Smith's fixed-point theorem~\cite{Smith}, in chain form. Compare Miller~\cite[Proposition~4.4 and Corollary~4.5]{Miller}.

\begin{lemma}\label{lem:smith}
Suppose $K$ is exact over $\F_2$ and a permutation $\tau$ of the ground set preserves $K$ with $\tau^2=1$. Then the chains fixed by $\tau$ are exact over $\F_2$.
\end{lemma}

\begin{proof}
On the chain spaces put $N=1+\tau$, $I=\im N$ and $B=\ker N$, taking images and kernels separately at each length. Since $N$ commutes with $\partial$, both $I$ and $B$ are preserved by the boundary maps. Also $N^2=0$. On a pair of interchanged basis chains, the image and kernel are both spanned by their sum. On a fixed chain the image is zero. Thus, writing $\langle\tau\rangle$ for the group generated by $\tau$, we have
\[
                     B=I\oplus C(K^{\langle\tau\rangle};\F_2)
\]
as spaces with boundary maps, because all subchains of a fixed chain are fixed.

We prove exactness of $B$ by descending induction on length. Above the maximum length all spaces vanish. Suppose $I$ is exact at length $i+1$, and let $z\in B_i$ have zero boundary. In the original spaces write $z=\partial y$. Since $\partial Ny=Nz=0$, exactness in $I$ gives $Ny=\partial Nw$ for some $w$ of length $i+2$. Now $y-\partial w$ belongs to $B_{i+1}$ and has boundary $z$. This proves exactness of $B$ at length $i$ and hence exactness of both direct summands there. This also supplies the induction hypothesis for the next length.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:oliver}]
Start with $K=K(\Delta)$. By Lemma~\ref{lem:tree} it is exact over $\F_2$. Apply Lemma~\ref{lem:smith} successively to generators of the order-two factors of $P$. They commute, so each acts on the chains already fixed by its predecessors. We obtain exactness of $K^P$ over $\F_2$.

The same chains are exact over the rationals $\Q$. Indeed, each boundary matrix has integer entries, and its rank over $\Q$ is at least its rank over $\F_2$, as seen by taking a nonzero minor modulo two. At each length the sum of the ranks of the incoming and outgoing maps is at most the dimension of the space since $\partial^2=0$. Over $\F_2$ this is an equality, so it is also an equality over $\Q$.

Choose $g\in\Gamma_1$ whose coset generates $\Gamma_1/P$. By normality $g$ permutes the chains of $K^P$. Write $C_i=C_i(K^P;\Q)$ and $Z_i=\ker(\partial:C_i\to C_{i-1})$, with $Z_{-1}=0$. The boundary induces an isomorphism $C_i/Z_i\to Z_{i-1}$ commuting with $g$. Taking a basis of $Z_i$ and extending it to $C_i$ gives
\[
              \tr(g|C_i)=\tr(g|Z_i)+\tr(g|Z_{i-1}).
\]
The alternating sum over $i\ge0$ vanishes by cancellation. In the chain basis $g$ is a permutation matrix, so its trace, the sum of its diagonal entries, counts fixed chains. A $P$-fixed chain is fixed by $g$ precisely when it is fixed by $\Gamma_1$. We have proved
\[
               \sum_{\sigma\in K^{\Gamma_1}}(-1)^{|\sigma|}=0 ,
\]
where $|\sigma|$ is the length, including zero.

By normality $\Gamma/\Gamma_1$ acts on $K^{\Gamma_1}$. Each orbit has size dividing the group order, since the elements carrying a given chain to any prescribed image form a coset of its stabilizer, the subgroup fixing that chain. Thus every orbit of size greater than one has size divisible by $\ell$. All chains in an orbit have the same length. Reducing the last identity modulo $\ell$ gives
\begin{equation}\label{eq:chains}
               \sum_{\sigma\in K^\Gamma}(-1)^{|\sigma|}\equiv0\pmod\ell .
\end{equation}

Finally, let $w(S)$ be the total weight of invariant chains with top face $S$, assigning the empty chain to $\varnothing$ with weight $1$. For nonempty invariant $S\in\Delta$, deleting the last entry gives
\[
       w(S)=-\!\!\sum_{\substack{T\subsetneq S\\ T\ \mathrm{invariant}}}w(T).
\]
All subsets of $S$ are allowed, and its invariant subsets correspond to subsets of its $o_\Gamma(S)$ orbits. Induction and the binomial identity $(1-1)^{o_\Gamma(S)}=0$ give $w(S)=(-1)^{o_\Gamma(S)}$. Summing by the top face in~\eqref{eq:chains} proves the proposition.
\end{proof}

\section{The alternating sum on the blocks}\label{sec:parity}

Fix a family $\FF$ as in Theorem~\ref{th:family}. Set
\[
       h=\max_{H\in\FF}|V(H)|,\qquad Q=2^d ,
\]
where $d$ is the least power of two with $2^d\ge h$. Thus $Q$ depends only on the family. Throughout the proof a graph on a specified vertex set includes all vertices of that set, even if some are isolated. We denote its number of edges by $e(G)$.

A \emph{homomorphism} from $H$ to $J$ is a map $\varphi:V(H)\to V(J)$ such that $\varphi(x)\varphi(y)\in E(J)$ whenever $xy\in E(H)$. Write $H\to J$ if such a map exists. The map need not be injective. For $r\ge1$ put
\begin{equation}\label{eq:A}
      \XX_r=\{J\text{ on }[r]: H\nrightarrow J \text{ for all }H\in\FF\},
      \qquad A_r=\sum_{J\in\XX_r}(-1)^{e(J)} .
\end{equation}
The edgeless graph contributes $1$. To see why homomorphisms occur, consider a path on three vertices. It maps to $K_2$, with both ends sent to the same vertex. If the vertices of $K_2$ are replaced by independent sets of size at least two and all edges between the sets are added, the two ends can be placed at distinct vertices. This observation extends as follows.

We use the following form of the reduction of Chakrabarti, Khot and Shi~\cite[Lemma~4.2]{CKS}, applied to each member of the family. See also~\cite[Section~3.1]{BBKN} for the homomorphism formulation.

\begin{lemma}\label{lem:lift}
Let $B_1,\ldots,B_r$ be disjoint sets of size at least $h$. Given a graph $J$ on $[r]$, form $G$ by making each $B_i$ independent and placing all edges between $B_i$ and $B_j$ precisely when $ij\in E(J)$. Then $G$ is $\FF$-free if and only if $J\in\XX_r$.
\end{lemma}
\begin{proof}
Projecting each $B_i$ to $i$ takes any copy of $H$ in $G$ to a homomorphism $H\to J$. Conversely, given such a homomorphism for $H\in\FF$, assign the vertices sent to $i$ to distinct vertices of $B_i$. There are at most $h$ such vertices for each $i$. Every required edge is present between the corresponding blocks. The resulting injection gives a copy of $H$, including any isolated vertices.
\end{proof}

The following is the parity argument of Chakrabarti, Khot and Shi~\cite[Lemma~3.2]{CKS}, written in the language of homomorphisms.

\begin{lemma}\label{lem:parity}
If $r\equiv1\pmod{Q-1}$, then $A_r$ is odd. In particular,
\[
                         1\le |A_r|\le 2^{\binom r2}.
\]
\end{lemma}
\begin{proof}
Since $A_1=1$, it suffices to show that $A_r\equiv A_{r-Q+1}\pmod 2$ for $r\ge Q$. Select $Q$ vertices and label them by all binary strings of length $d$. Regard these strings as the leaves of a rooted binary tree, with each initial segment representing a node. Act on the leaves by all automorphisms of the rooted tree, fixing the remaining vertices. This group has order a power of two. Indeed, at the root one may interchange the subtrees and act independently within each, giving the recursion $a_d=2a_{d-1}^2$ for its order, with $a_0=1$.

Modulo two, $A_r$ counts graphs in $\XX_r$. The group preserves $\XX_r$, and every orbit of graphs of size greater than one has even size. We therefore count only invariant graphs. The group is transitive on the leaves, so each outside vertex sees all the leaves or none. Two unordered pairs of leaves lie in the same orbit precisely when their first differing coordinates agree in position. Indeed this position determines the depth of their last common ancestor. One can move that ancestor to any other node at the same depth, then move the two leaves independently in its two subtrees.

Fix the edges outside the leaves and the incidences from outside vertices to the leaves. The internal edges are now determined by a set $I\subseteq[d]$ of first differing positions. Write $j=|I|$. Reading the bits in $I$ gives a proper colouring with $2^j$ colours, since adjacent leaves differ in one of these positions. Conversely the leaves whose bits outside $I$ are all zero form a clique of order $2^j$. Replacing the leaves by this clique with the same outside neighbours gives a graph admitting homomorphisms in both directions with the original graph. One map uses the colouring, and the other includes the clique. Composition of maps shows that membership in $\XX_r$ for the original graph therefore depends only on $j$.

There are $\binom dj$ choices with a given $j$. Since $d$ is a power of two, repeated squaring gives $(1+x)^d=1+x^d$ over $\F_2$. Only $j=0$ and $j=d$ can contribute modulo two. The latter gives a $K_Q$, which contains each $H\in\FF$ and is forbidden. For $j=0$ the leaves can be replaced by a single vertex. The choices of the outside edges and incidences then correspond bijectively to graphs on $r-Q+1$ labelled vertices, with the same homomorphism tests. This proves the recurrence. Iteration gives oddness, and the upper bound counts all graphs on $[r]$.
\end{proof}

\section{Large prime factors and cliques}\label{sec:arithmetic}

We need many primes $q$ for which $q-1$ has a large prime factor $\ell$, with sufficiently many choices of $q$ for the same $\ell$. The lower bound on $\ell$ will make each internal orbit contain a clique. The upper bound $\ell\le X^b$ with $b<1$ will force many primes $q\le X$ to share the same $\ell$.

\subsection{The arithmetic input}

Let $\pi(X)$ be the number of primes at most $X$, and let $P^+(m)$ denote the largest prime factor of an integer $m>1$, with $P^+(1)=1$. All logarithms are natural unless a base is indicated. The notation $o(1)$ denotes a quantity tending to zero as the parameter tends to infinity. We use the following specialization of the prime-predecessor theorem. This is the only analytic number theory input to the proof.

\begin{theorem}[OpenAI~{\cite[Theorem~1.1 and (1.3)]{PD}}]\label{th:pd}
For each fixed real $v$ with $1/2<v<1$, as $X\to\infty$,
\[
    \#\{q\le X:q\text{ prime},\ P^+(q-1)\le X^v\}
             =\bigl(1+\log v+o(1)\bigr)\pi(X).
\]
\end{theorem}

For clarity, the largest-factor consequence (1.3) of~\cite{PD} gives the limiting proportion $\rho(u)$ at the cutoff $X^{1/u}$ for fixed $u\ge1$. The Dickman function $\rho$ equals $1$ on $[0,1]$ and satisfies $u\rho'(u)=-\rho(u-1)$ for $u>1$. Thus $\rho(u)=1-\log u$ on $[1,2]$. Taking $u=1/v$ gives Theorem~\ref{th:pd}. Lichtman~\cite[Theorem~1.3]{Lichtman} also states a quantitative refinement of this estimate. Both works are preprints. We use only the displayed fixed-$v$ limit. In particular, the proof below does not require a rate of convergence or an estimate for primes in a prescribed residue class.

\begin{lemma}\label{lem:primes}
Fix $1/2<a<b<1$. There is a constant $c=c(a,b)>0$ such that for all sufficiently large $X$ at least $cX/\log X$ primes $q\le X$ satisfy
\begin{equation}\label{eq:interval}
                    X^a<\ell=P^+(q-1)\le X^b .
\end{equation}
\end{lemma}
\begin{proof}
Subtract the formula of Theorem~\ref{th:pd} at $v=a$ from that at $v=b$. The resulting count is $(\log(b/a)+o(1))\pi(X)$, and $\log(b/a)>0$.

For completeness, put $m=\lfloor X/2\rfloor$. The largest coefficient of $(1+x)^{2m}$ is the central one, so
\[
              \frac{4^m}{2m+1}\le\binom{2m}{m}\le (2m)^{\pi(2m)}.
\]
For the upper bound, the exponent of a prime $p$ in the binomial coefficient is
$\sum_{j\ge1}(\lfloor 2m/p^j\rfloor-2\lfloor m/p^j\rfloor)$, by counting multiples of $p^j$ in each factorial. Each term is zero or one and vanishes if $p^j>2m$. Hence the contribution of each prime is at most $2m$. Taking logarithms proves $\pi(X)\ge c_0X/\log X$ for an absolute $c_0>0$ and all sufficiently large $X$.
\end{proof}

\subsection{Cliques in the graphs of differences}

For a prime $q$ write $\F_q$ for the integers modulo $q$, a field, and $\F_q^\times$ for its multiplicative group of nonzero elements. If $D$ is a subgroup of $\F_q^\times$ with $-1\in D$, let $B(q,D)$ be the graph on $\F_q$ with $x$ and $y$ adjacent precisely when $x-y\in D$. This is a simple undirected graph because $0\notin D$ and $D=-D$. These are generalized Paley graphs. Babai, Banerjee, Kulkarni and Naik~\cite[Lemma~3.2 and Corollary~3.5]{BBKN} used a clique estimate for these graphs to exclude internal edge orbits. For our parameters the following elementary estimate suffices. We prove the induced-edge bound we need by a finite Fourier calculation, as in the spectral estimate of Alon and Chung~\cite[Lemma~2.3]{AC}.

\begin{lemma}\label{lem:clique}
Let $\delta=|D|/q$. If $q\delta^h>h\sqrt q$, then $B(q,D)$ contains $K_h$.
\end{lemma}
\begin{proof}
Put $\zeta=\exp(2\pi\mathrm i/q)$ and $\lambda_t=\sum_{x\in D}\zeta^{tx}$ for $t\in\F_q$. These numbers are real since $D=-D$. The geometric series identity gives
\[
             \sum_{t\in\F_q}\zeta^{tu}=
                \begin{cases} q & u=0,\\0 & u\ne0.\end{cases}
\]
Expanding the square and using this identity gives
$\sum_t|\lambda_t|^2=\sum_{x,y\in D}\sum_t\zeta^{t(x-y)}=q|D|$.
For $t\ne0$ the value $\lambda_t$ is constant on $tD$, which has $|D|$ elements. It follows that $|\lambda_t|\le\sqrt q$ for $t\ne0$.

For a nonempty set $W\subseteq\F_q$ let $b_t=\sum_{x\in W}\zeta^{tx}$. As above $\sum_t|b_t|^2=q|W|$. The number of ordered adjacent pairs in $W$ is
\begin{align*}
 \sum_{x,y\in W}\sum_{z\in D}\frac1q\sum_{t\in\F_q}\zeta^{t(z-x+y)}
      &=\frac1q\sum_{t\in\F_q}\lambda_t|b_t|^2\\
      &\ge \frac{|D|}{q}|W|^2-\sqrt q\,|W|.
\end{align*}
Consequently some vertex in $W$ has at least $\delta|W|-\sqrt q$ neighbours in $W$.

Start with $W_0=\F_q$. Choose such a vertex in $W_j$ and let $W_{j+1}$ be its neighbours within $W_j$. After $j$ choices the chosen vertices form a clique and every member of $W_j$ is adjacent to all of them. Inductively,
\[
          |W_j|\ge q\delta^j-j\sqrt q ,
\]
since $\delta\le1$. The right-hand side is positive for $0\le j\le h$ by hypothesis. Thus we can choose $h$ distinct vertices as required.
\end{proof}

\section{A group action for a prescribed partition}\label{sec:action}

Our construction combines the simultaneous scalar action of Chakrabarti, Khot and Shi~\cite[Section~4, equation~(9)]{CKS} with the affine actions on prime blocks in~\cite[Theorem~3.6 and Section~5.1]{BBKN}. We choose the same odd prime $\ell$ for the multiplier order on every prime block in a given partition. We first recall two elementary facts about fields.

For every $i\ge1$ a field of order $2^i$ exists. Indeed, split the polynomial $x^{2^i}-x$ over an extension of $\F_2$. Such an extension can be obtained by successively adjoining roots, taking the polynomial ring modulo an irreducible factor at each step. This quotient is a field by the Euclidean algorithm, and each step produces a linear factor of the remaining polynomial. The polynomial has derivative $-1$, hence $2^i$ distinct roots. They form a field since raising to the power $2^i$ preserves sums and products in characteristic two, and the inverse of a nonzero root is again a root. Denote this field by $\F_{2^i}$. Its additive group is a direct product of groups of order two, by taking a basis over $\F_2$.

The multiplicative group of any finite field is cyclic. To see this let $m$ be the least common multiple of the orders of its nonzero elements. For each prime power $p^a$ exactly dividing $m$, take an element of order divisible by $p^a$ and raise it to the power given by its order divided by $p^a$. This gives an element of order $p^a$. The product over the different primes has order $m$, since the factors commute and have pairwise coprime orders. Indeed, a power making the product trivial must kill each factor, as can be seen by raising it to the product of the other orders. Every nonzero element is a root of $x^m-1$, so there are at most $m$ such elements. The powers of the element just constructed exhaust them.

For primes $q$ and $\ell$ with $\ell$ odd and $\ell\mid q-1$, let $U_{q,\ell}$ be the subgroup of $\F_q^\times$ of order $\ell$, generated by the $(q-1)/\ell$-th power of a generator. Define
\[
               D_{q,\ell}=U_{q,\ell}\cup(-U_{q,\ell}).
\]
Since $-1$ has order two, it does not lie in $U_{q,\ell}$. Thus $D_{q,\ell}$ is a subgroup of order $2\ell$.

For $n\ge2$ write
\begin{equation}\label{eq:Mn}
               J_n=\lfloor\log_2 n\rfloor,\qquad
               M_n=\prod_{i=1}^{J_n}(2^i-1).
\end{equation}
Excluding prime divisors of $M_n$ will ensure cyclicity in the middle of the group construction.

\begin{proposition}\label{prop:partition}
Let $\ell$ be an odd prime. Suppose $[n]$ is partitioned into $r$ blocks, each of size at least $h$, of the following two kinds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Ordinary blocks have power-of-two sizes, with repetitions allowed.
\item Prime blocks have pairwise distinct odd prime sizes $q$ with $q\nmid M_n$ and $\ell\mid q-1$. Each graph $B(q,D_{q,\ell})$ contains $K_h$.
\end{enumerate}
If the property of being $\FF$-free is nonevasive on $[n]$, then $\ell\mid A_r$.
\end{proposition}

\begin{proof}
Let $E=\binom{[n]}2$ be the possible edges, and let $\Delta$ consist of edge sets of $\FF$-free graphs on $[n]$. It is decreasing and contains the empty set because each $H\in\FF$ has an edge. Every permutation of the vertices induces a permutation of $E$ preserving $\Delta$.

\paragraph{The group.}
Identify each ordinary block of size $2^i$ with $\F_{2^i}$. On these blocks take all translations $x\mapsto x+t$ independently, and denote their product by $P$. Choose a generator $\alpha_B$ of the multiplicative group of the field on each ordinary block $B$. Let $c$ act on all ordinary blocks \emph{simultaneously}, by $x\mapsto\alpha_B x$ on $B$. Let $C=\langle c\rangle$. Its order is the least common multiple of the numbers $|B|-1$ for the ordinary blocks, and divides $M_n$. Conjugating a translation by $c$ multiplies its parameter by the corresponding $\alpha_B$, so $c$ normalizes $P$. Moreover $P\cap C$ is trivial since a translation fixing zero is the identity.

Identify a prime block of size $q$ with $\F_q$. On this block use the group of affine maps
\[
                x\longmapsto ux+t,\qquad
                     u\in U_{q,\ell},\quad t\in\F_q .
\]
Its translations form a normal subgroup of order $q$, since taking the multiplier $u$ defines a homomorphism onto $U_{q,\ell}$ with this kernel. Use these affine groups independently on the prime blocks, and independently of the ordinary blocks.

Let $\Gamma$ be the resulting permutation group and let $\Gamma_1$ be the subgroup for which all prime-block multipliers are one. Empty factors are understood to be trivial. The subgroup $P$ is normal in $\Gamma_1$ since the prime blocks are disjoint from the ordinary blocks and $c$ normalizes $P$. The subgroup $\Gamma_1$ is normal in $\Gamma$, being the kernel of the homomorphism recording all the prime-block multipliers. Thus
\[
  \Gamma_1/P\ \cong\ C\times\prod_{q}(\F_q,+),
        \qquad
  \Gamma/\Gamma_1\ \cong\ \prod_q U_{q,\ell},
\]
where $q$ ranges over the prime blocks. In the first isomorphism we have used that every permutation on the ordinary blocks generated by $P$ and $c$ is uniquely a translation followed by a power of $c$, with the exponent taken modulo $|C|$. Existence follows from normalization and uniqueness from $P\cap C=\{1\}$. The factors in the first product are cyclic of pairwise coprime orders. Indeed the primes $q$ are distinct and avoid $M_n$, a multiple of $|C|$. A tuple of their generators therefore generates the product. The other quotient has order a power of $\ell$. Since $P$ is a direct product of groups of order two, all hypotheses on the group in Proposition~\ref{prop:oliver} hold.

\paragraph{The edge orbits.}
Within an ordinary block, powers of $c$ multiply a nonzero difference by all nonzero field elements, and translations move the first endpoint arbitrarily. Thus all internal pairs of this block form one orbit, even when other blocks have the same size. This orbit contains a clique of order $h$.

In a prime block take an edge with difference $z\ne0$. Its orbit consists of the pairs with differences in $zD_{q,\ell}$, since reversing the two endpoints negates the difference and translations are arbitrary. Multiplication by $z^{-1}$ identifies this orbit graph with $B(q,D_{q,\ell})$, so it too contains a clique of order $h$. Any such clique contains every $H\in\FF$. Hence no invariant member of $\Delta$ contains any internal edge.

Finally, translations on any two different blocks are independent and transitive on the respective blocks. The edges joining them form a single orbit. As the group preserves each block setwise, different pairs of blocks give different orbits.

\paragraph{The congruence.}
Label the blocks by $[r]$. The invariant members of $\Delta$ now correspond, by Lemma~\ref{lem:lift}, exactly to the graphs $J\in\XX_r$. The number of orbits selected is $e(J)$, regardless of the sizes of those orbits. Consequently
\[
                        \invsum_\Gamma(\Delta)=A_r .
\]
Proposition~\ref{prop:oliver} gives the result.
\end{proof}

\section{Proof of Theorem~\ref{th:family}}\label{sec:main}

Fix $\FF$, and retain $h,Q$ from Section~\ref{sec:parity} and $J_n,M_n$ from~\eqref{eq:Mn}. Let
\[
          X=\sqrt n,\qquad
          a=1-\frac1{4h},\qquad b=1-\frac1{8h}.
\]
Then $1/2<a<b<1$. We take $n$ sufficiently large in terms of $h$. We will use a single number of blocks, chosen \emph{before} selecting any primes. Let $r$ be the least integer satisfying
\begin{equation}\label{eq:r}
              r\ge J_n+Q+1,\qquad r\equiv1\pmod{Q-1}.
\end{equation}
In particular $r\le J_n+2Q$ and Lemma~\ref{lem:parity} applies to $A_r$.

\paragraph{Many choices of the final prime.}
By Lemma~\ref{lem:primes} there are at least $cX/\log X$ primes $q\le X$ with $X^a<\ell=P^+(q-1)\le X^b$, where $c>0$ depends only on $h$. For all such pairs, $q>\ell>X^a$, so both primes are odd and $q\ge h$ for large $n$. With $D=D_{q,\ell}$ and $\delta=2\ell/q$ we have
\[
        q\delta^h=(2\ell)^h q^{1-h}
              \ \ge\ 2^h X^{ah+1-h}=2^h X^{3/4}>h\sqrt q
\]
for large $n$. Thus $B(q,D_{q,\ell})$ contains $K_h$ by Lemma~\ref{lem:clique}.

Discard all $q$ dividing $M_n$. A product of $t$ distinct primes is at least $2^t$, so this removes at most
\[
          \log_2 M_n\le \sum_{i=1}^{J_n}i=\frac{J_n(J_n+1)}2
\]
primes. Group the remaining $q$ according to their value of $\ell$, and discard every group containing fewer than $Q^2$ primes. There are at most $X^b$ possible values of $\ell$, so this costs at most $Q^2 X^b$ further primes $q$. Since $b<1$ is fixed and $J_n\le 2\log_2 X$, the two losses together are $o(X/\log X)$.

Let $\LL$ be the set of distinct primes $\ell$ whose groups remain. For a given $\ell$, every $q$ in its group has the form $1+j\ell$ with $1\le j<X/\ell$. Hence the group has at most $X/\ell\le X^{1-a}$ members. Since at least $cX/(2\log X)$ primes $q$ remain, we obtain
\begin{equation}\label{eq:many}
                          |\LL|\ge \frac{c X^a}{2\log X}.
\end{equation}

\paragraph{Exactly $r$ blocks for every $\ell$.}
Fix any $\ell\in\LL$. Among the at least $Q^2$ corresponding primes $q$, choose $Q$ distinct ones $q_1,\ldots,q_Q$ in the same residue class $u$ modulo $Q$. This is possible by the pigeonhole principle. As $Q$ is a power of two and $u$ is odd, multiplication by $u$ permutes all residue classes modulo $Q$. Choose $s$ with $1\le s\le Q$ and $su\equiv n\pmod Q$. Use the first $s$ primes as the sizes of the prime blocks. Their sum $S$ satisfies
\[
                    S\equiv n\pmod Q,\qquad S\le QX .
\]
In particular $n-S$ is a positive multiple of $Q$ for all sufficiently large $n$. This choice also covers $n\equiv0\pmod Q$, when $s=Q$.

The binary expansion of $n-S$ expresses it as a sum of at most $J_n+1$ powers of two. Each is at least $Q$, because divisibility by $Q=2^d$ makes the last $d$ binary digits zero. Splitting any term larger than $Q$ into two equal halves adds exactly one term and keeps all terms at least $Q$. Until every term equals $Q$ another split is possible. Thus every number of terms from the initial count up to $(n-S)/Q$ is attainable. Our choice of $r$ in~\eqref{eq:r} gives enough room for all $1\le s\le Q$. Indeed,
\[
              J_n+1\le r-s\le J_n+2Q
                        \le \frac{n-Q\sqrt n}{Q}\le\frac{n-S}{Q}
\]
for all sufficiently large $n$. The third inequality holds because $Q$ is fixed while $J_n$ grows only logarithmically. Stop when there are $r-s$ terms and use them for the ordinary blocks. Together these sizes give a partition of $[n]$ into exactly $r$ blocks satisfying Proposition~\ref{prop:partition}.

\paragraph{Simultaneous divisibility.}
Suppose that the property of being $\FF$-free is nonevasive at this order $n$. Apply Proposition~\ref{prop:partition} separately to the partition just constructed for each $\ell\in\LL$. The selected prime blocks, their number $s$, and the sizes of the ordinary blocks may all change. By~\eqref{eq:A} the integer $A_r$ depends only on $\FF$ and $r$, both of which were fixed before $\ell$ was chosen. Thus
\[
                         \prod_{\ell\in\LL}\ell\ \mid\ A_r ,
\]
since the primes in $\LL$ are distinct. Lemma~\ref{lem:parity} gives $A_r\ne0$. Taking logarithms, using $\ell>X^a$ and~\eqref{eq:many}, gives
\[
       \frac{ac}{2}\,X^a
        \ \le\ \sum_{\ell\in\LL}\log\ell
        \ \le\ \log |A_r|
        \ \le\ \binom r2\log 2
        \ \le\ \frac{(J_n+2Q)^2}{2}\log 2 .
\]
The left side is a positive constant times $n^{a/2}$, whereas the right side grows at most as a constant times $(\log n)^2$. This contradiction proves Theorem~\ref{th:family} and hence Theorem~\ref{th:single}.\hfill$\square$

\section{Concluding remarks}\label{sec:remarks}

The proof uses only a lower bound for the number of primes in~\eqref{eq:interval}. In fact, for the chosen $a,b$ it suffices that this number divided by $X^b$ tend to infinity. The discarded groups then still account for a vanishing fraction of the primes counted. Dividing the remaining count by $X^{1-a}$ gives at least $X^{a+b-1}$ distinct moduli for large $X$. Since $a+b>1$, this again yields the contradiction. No assertion about the least prime in an individual progression is needed.

For a single prescribed graph, it is natural to ask whether one can remove the lower threshold on the order of the input.

\begin{question}
For every graph $H$ with an edge and every $n\ge |V(H)|$, is $D_H(n)=\binom n2$?
\end{question}

For finite families, proving evasiveness at every order for which the property is nontrivial would give the full Aanderaa--Karp--Rosenberg conjecture. Indeed, fix $n$ and take the edge-minimal members of any nontrivial increasing property on $[n]$. They form a finite nonempty family of graphs, each having an edge. On $[n]$, containing a member of this family is exactly the original property. Theorem~\ref{th:family} fixes the family first and then takes $n$ sufficiently large, so it does not give that conclusion.

\paragraph{Provenance and use of artificial intelligence.}
Ruilin Shi selected the problem, directed the investigation toward exact evasiveness for fixed subgraph containment and requested the extension to finite families. OpenAI's ChatGPT generated substantial parts of the proof, including the construction using several prime moduli. It also drafted the manuscript and assisted with the review of the arguments. As part of a good-faith effort to cite prior work accurately, web searches were followed by comparisons with the original papers. OpenAI's Codex was used to edit the source, compile it with pdf\LaTeX{} and inspect the output. The statement and application of Theorem~\ref{th:pd} were checked without independently reproducing its analytic proof.

\end{document}